\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{braket}
\usepackage{prettyref}

\usepackage[numbers]{natbib}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{observation}[theorem]{Observation}

\newtheorem{fact}[theorem]{Fact}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newrefformat{app}{Appendix~\ref{#1}}
\newrefformat{cor}{Corollary~\ref{#1}}
\newrefformat{exa}{Example~\ref{#1}}
\newrefformat{fact}{Fact~\ref{#1}}
\newrefformat{obs}{Observation~\ref{#1}}
\newrefformat{prob}{Problem~\ref{#1}}
\newrefformat{prop}{Proposition~\ref{#1}}
\newrefformat{eq}{Equation~\eqref{#1}}
\newrefformat{def}{Definition~\ref{#1}}

\newcommand{\paren}[1]{\left(#1\right)}
\newcommand{\sqbra}[1]{\left[#1\right]}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}

\newcommand{\Nat}{\mathbb{N}}
\newcommand{\Integers}{\mathbb{Z}}
\newcommand{\Complex}{\mathbb{C}}

\newcommand{\Vars}{\mathcal{V}}
\newcommand{\Basis}{\mathcal{B}}
\newcommand{\Terms}{\mathcal{T}}
\newcommand{\Nf}{\mathcal{N}}
\newcommand{\FV}{\mathcal{FV}}
\newcommand{\subst}{\theta}
\newcommand{\emp}{\varepsilon}
\newcommand{\vword}{\operatorname{wd}}

\newcommand{\tow}{\mathrel{\rightarrow_{w}}}
\newcommand{\toli}{\mathrel{\rightarrow_{\mathrm{li}}}}
\newcommand{\eqw}{\mathrel{=_{w}}}
\newcommand{\neqw}{\mathrel{\neq_{w}}}

\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\tailtag}{\mathrm{tail}}
\newcommand{\tail}{\mathrel{\sim_{\tailtag}}}
\newcommand{\nottail}{\mathrel{\not\sim_{\tailtag}}}
\newcommand{\tailclass}[1]{\sqbra{#1}_{\tailtag}}

\newcommand{\wchar}{\widehat{W}}
\newcommand{\Ord}{\nu}
\newcommand{\weight}{\omega}

\newcommand{\qcoeff}{\sqbra{q}}
\newcommand{\coeff}[1]{\sqbra{q^{#1}}}
\newcommand{\Hurwitz}{\zeta_{\mathrm{H}}}
\newcommand{\res}{\operatorname*{Res}}
\newcommand{\repart}{\operatorname{Re}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\A}{\mathcal{A}}
\newcommand{\At}{\A_{\mathrm{tr}}}

\newcommand{\I}{\mathbf{I}}
\newcommand{\B}{\mathbf{B}}
\newcommand{\W}{\mathbf{W}}
\newcommand{\M}{\mathbf{M}}
\newcommand{\X}{\mathbf{X}}
\newcommand{\D}{\mathbf{D}}
\newcommand{\E}{\mathbf{E}}
\newcommand{\Y}{\mathbf{Y}}
\newcommand{\Church}[1]{\mathbf{#1}}
\newcommand{\two}{\Church{2}}

\newcommand{\BMI}{\mathbf{BMI}}
\newcommand{\BWI}{\mathbf{BWI}}

\title[Generalised traces and spectral zeta functions]{Generalised traces and spectral zeta functions for non-erasing fragments of combinatory logic}
\author{Takuma Imamura}
\address{Independent Researcher, Kyoto, Japan.}
\email{imamura.takuma.66s@kyoto-u.jp}

\begin{document}

\begin{abstract}
In the previous paper \citep{Imamura_2026a}, the author introduced the $x$--trace of a non-normalising term in the $\BMI$--fragment of combinatory logic and used it to prove the non-existence of a fixed-point combinator in this fragment.
In the present paper, we generalise the trace to an arbitrary non-erasing fragment of combinatory logic by tracking all variables and all duplicative contractions simultaneously.
We give conditions on the reduction rules under which the tail equivalence class of the trace is invariant under weak equivalence.
We prove that the algebra of generalised traces has no $\Y_{r}$--element for any $r\geq1$ in a class of non-erasing fragments, including $\BMI$ and its extensions by non-zero Church numerals $\mathbf{k} fx \tow f^{k}x$.
Consequently $Yx\neqw x^{r}\paren{Yx}$ for every $x$--free term $Y$ in these fragments.
We associate a regularised spectral zeta function $Z^{\omega}_{t}\paren{s, a; q}$ with each non-normalising term $t$.
For bases in this class containing $\B$ and $\M$, the coefficient of $q$ extends to an entire function of $s$ for every such term if and only if all duplicative primitives are unary.
\end{abstract}

\maketitle

\section*{Introduction}

\subsection{Background}

Consider the $\BMI$--fragment of combinatory logic whose reduction rules are given by
\[
\B xyz\tow x\paren{yz},\qquad \M x\tow xx,\qquad \I x\tow x.
\]
For each variable $x$, the term $F_{x}:=\M\paren{\B x\M}$ satisfies
\[
F_{x}\tow \B x\M\paren{\B x\M}\tow xF_{x}.
\]
Thus, the term $F_{x}$ gives a fixed point for $x$, but it depends on $x$.
Smullyan asked whether a fixed point can be chosen uniformly in $x$ by means of a combinator built from $\B$ and $\M$ alone (Problem~\#4 of the TLCA List of Open Problems~\citep{TLCA}).
The author proved that no combinator $Y$ satisfies $Yx\eqw x\paren{Yx}$ even in the $\BMI$--fragment \citep[Theorem~3.1]{Imamura_2026a}.

The proof uses the $x$--trace of a non-normalising term $t$.
Since $\M$ is the only primitive combinator that involves duplication, every infinite reduction sequence must contain an infinite number of $\M$--contractions.
At the $i$--th $\M$--contraction $\Gamma\sqbra{\M u} \toli \Gamma\sqbra{uu}$ in the leftmost-innermost reduction sequence of $t$, let $p_{i}$ and $q_{i}$ count the occurrences of $x$ strictly to the left of the redex $\M u$ and in the duplicated argument $u$, respectively.
The $x$--trace of $t$ is defined as the sequence
\[
\tau_{x}\paren{t}:=\paren{\paren{p_{i},q_{i}}}_{i\in\Nat}.
\]
For example, the $x$--trace of the aforementioned $F_{x}$ is $\paren{0,1},\paren{1,1},\paren{2,1},\ldots$ \citep[Section~4.1]{Imamura_2026a}.
The $x$--trace is invariant under weak equivalence, in the sense that, if $t \eqw u$, then $\tau_{x}\paren{t}$ and $\tau_{x}\paren{u}$ have a common tail (tail equivalence).

However, this construction does not work well in other fragments.
For example, adding a Church numeral $\two x y \tow x\paren{x y}$ to the $\BMI$--fragment breaks the invariance of $\tau_{x}$.
Indeed, for $\Omega := \M\M$, we have $\two x \Omega \tow x\paren{x\Omega}$, while their $x$--traces
\begin{align*}
\tau_{x}\paren{\two x \Omega} &= \paren{\paren{1, 0}, \paren{1, 0}, \ldots}, \\
\tau_{x}\paren{x\paren{x\Omega}} &= \paren{\paren{2, 0}, \paren{2, 0}, \ldots}
\end{align*}
are not tail equivalent.
This suggests assigning twice the weight of $x$ to the partial application $\two x$.

The aim of this paper is to extend the trace invariant to a broad class of fragments, including $\BMI + \two$, thereby generalising the non-existence theorem for fixed-point combinators.
We also ask how the occurrence of duplicative rules of higher arity is reflected in the spectral zeta functions of the traces.
We use the regularisation parameter as a generating variable, in the sense of enumerative combinatorics \citep{Stanley_2011,SF_1999}.
For applications of zeta functions to formal languages and to the primitive word conjecture, see \citet{BR_1990} and \citet{Petersen_1996}, respectively.

\subsection{Contributions}

We consider proper non-erasing rules, whose right-hand sides are built from the argument variables alone and contain each at least once.
A rule is duplicative if some variable occurs more than once on the right.

Our main result concerns two forms of rules (\prettyref{sec:forms}).
Form \textup{(U)} generalises $\M x\tow xx$ to $\X x\tow t_{\X}$, where $t_{\X}$ is any term built from $x$ alone, with arbitrary parenthesisation.
Form \textup{(R)} generalises $\B xyz\tow x\paren{yz}$ to
\[
\X x_{1}\cdots x_{n} \tow x_{j_{1}}\paren{\cdots\paren{x_{j_{m}}x_{n}}\cdots} \qquad\paren{n\geq2}.
\]
The word $j_{1}\cdots j_{m}$ over $\set{1,\ldots,n-1}$ must contain every letter and end in $n-1$.
The first occurrences must be in increasing order.
For instance, $12$ and $11$ give $\B$ and $\two$, respectively.

For any basis in which each rule is of the form \textup{(U)} or \textup{(R)}, we prove that for every $r\geq1$ and every term $Y$ in which $x$ does not occur,
\[
Yx\neqw x^{r}\paren{Yx}.
\]
Here $x^{r} u$ denotes the result of applying $x$ successively $r$ times to $u$.

The proof uses a single family of generalised traces.
At each duplicative contraction we record the primitive symbol, the words of variables in its arguments, a prefix word and the weight of the redex.
The ordinary trace reads the variables to the left of the redex in their order of occurrence.
For a partial application the weighted trace counts the occurrences of its arguments preceding the first use of the next argument on the right-hand side of the rule.
For example, the partial application $\two x$ contributes the word $xx$.
In \prettyref{sec:trace} we give criteria for weak equivalence to preserve these traces up to tail equivalence.

For rules of the forms \textup{(U)} and \textup{(R)}, neither trace magma has a $\Y_{r}$--element, i.e., an element $\xi$ satisfying $\xi b=b^{r}\paren{\xi b}$ for every $b$.
The weighted trace magma satisfies the defining identities of all the primitives, which gives the non-existence theorem for terms (\prettyref{thm:main}).
If a non-normalising term exists, the ordinary trace magma satisfies these identities precisely when every duplicative primitive is unary (\prettyref{cor:trfpc}).
The extensions of $\BMI$ in \prettyref{exa:failure} and \prettyref{exa:extensions} illustrate the distinction.

In \prettyref{sec:zeta} we add the length of the weighted prefix word to the weight of the redex to obtain its height.
Let $m_{t}\paren{n}$ count the duplicative contractions of height $n$ in the leftmost-innermost reduction of a non-normalising term $t$.
The regularised spectral zeta function satisfies
\[
\coeff{j}Z_{t}^{\weight}\paren{s,a;q}
=\sum_{m_{t}\paren{n}>j}\paren{a+n}^{-s}
\qquad\paren{j\geq0,\ a>0,\ \repart s>1},
\]
where $\coeff{j}$ denotes extraction of the coefficient of $q^{j}$.
Thus each height attained at least twice contributes a single summand to the coefficient of $q$.
For bases of the above class containing $\B$ and $\M$, we prove that the following are equivalent (\prettyref{thm:duplication}).

\begin{enumerate}
\item Every duplicative primitive is unary.
\item The ordinary trace is invariant under weak equivalence up to tail equivalence.
\item For every non-normalising term $t$, the function $\qcoeff Z_{t}^{\weight}\paren{s,1;q}$ extends to an entire function of $s$.
\end{enumerate}

To prove that the third condition implies the first, we construct a term with unbounded finite multiplicities from any duplicative rule of the form \textup{(R)} (\prettyref{prop:multiplicities}).

\section{Preliminaries}\label{sec:prelim}

We refer to \citet{CFC_1958} for combinatory logic and to \citet{Klop_1992} for term rewriting systems.
Throughout the paper, $\Nat$ denotes the set of non-negative integers.

\subsection{Terms and reduction rules}

Fix a countably infinite set $\Vars$ of variable symbols.
Let $\Basis$ be a set of constant symbols (called \emph{primitive combinators}) disjoint from $\Vars$.
The set $\Terms_{\Basis}$ of \emph{$\Basis$--terms} is defined inductively by
\[
t,u ::= x \mid \X \mid \paren{tu}, \qquad x\in\Vars,\quad\X\in\Basis.
\]
A term that contains no variable symbols is called a \emph{closed term} or a \emph{combinator}.
As usual, we assume that application $\paren{t, u} \mapsto \paren{tu}$ is left-associative and omit parentheses.
For each $t \in \Terms_{\Basis}$, let $\FV\paren{t}$ denote the set of all variable symbols occurring in $t$.
For a term or word $u$ and a variable symbol $x$, let $\abs{u}_{x}$ denote the number of occurrences of $x$ in $u$.
To each $\X \in \Basis$, we assign a single term rewriting rule of the form
\begin{equation}\label{eq:rule}
\X x_{1}\cdots x_{n}\tow t_{\X},
\end{equation}
called the \emph{reduction rule} for $\X$, where $n\geq1$ is the \emph{arity} of $\X$, $x_{1}, \ldots, x_{n}$ are distinct variable symbols and $t_{\X}$ is a $\Basis$--term with $\FV\paren{t_{\X}} \subseteq \set{x_{1},\ldots,x_{n}}$.
We extend each substitution $\subst\colon\Vars\to\Terms_{\Basis}$ to terms by
\[
\subst\paren{\X}:=\X,\qquad \subst\paren{tu}:=\subst\paren{t}\subst\paren{u}.
\]
With $\subst\paren{x_{i}}=u_{i}$ for $1\leq i\leq n$, the corresponding instance of \eqref{eq:rule} is
\[
R=\X u_{1}\cdots u_{n}\tow R'=\subst\paren{t_{\X}}.
\]
For any context $\Gamma\sqbra{-}$, this gives the contraction $\Gamma\sqbra{R}\tow\Gamma\sqbra{R'}$.
The resulting term rewriting system is called $\Basis$--combinatory logic.
We denote the reflexive transitive closure and the equivalence closure of $\tow$ by $\tow^{\ast}$ and $\eqw$, respectively.

\begin{definition}\label{def:primitives}
A primitive combinator $\X$ is said to be \emph{proper} if $t_{\X}$ contains no constant symbols.
It is said to be \emph{non-erasing} if $\FV\paren{t_{\X}}=\set{x_{1},\ldots,x_{n}}$.
It is said to be \emph{duplicative at $x_{i}$} if $x_{i}$ occurs at least twice in $t_{\X}$, and \emph{duplicative} if it is duplicative at some $x_{i}$.
A contraction of a duplicative primitive combinator is called a \emph{duplicative contraction}.
\end{definition}

For example, consider the $\BMI$--fragment, whose reduction rules are
\[
\B xyz\tow x\paren{yz},\qquad \M x\tow xx,\qquad \I x\tow x.
\]
All three primitive combinators are proper and non-erasing, and $\M$ is the only duplicative one.

If every primitive combinator is proper, every infinite reduction sequence contains infinitely many duplicative contractions.
Indeed, each non-duplicative contraction strictly decreases the number of occurrences of constant symbols.

\subsection{Leftmost-innermost reduction}

A term is said to be \emph{normal} if it contains no redex, and \emph{normalising} if it has a weak normal form.
Let $\Nf_{\Basis}$ be the set of all normal $\Basis$--terms.
We say that a term is \emph{strongly normalising} if no infinite weak reduction sequence starts from it.

Regard application as a binary function symbol and the primitive combinators as constant symbols.
Then $\Basis$--combinatory logic is an orthogonal term rewriting system.
Indeed, each left-hand side is linear, and no two distinct rules overlap at the root since each primitive combinator has a single reduction rule.
Moreover, every proper non-variable subterm of a left-hand side has the same head with fewer arguments and hence cannot unify with any left-hand side.

\begin{fact}[{\citep[Theorems~2.1.5 and 2.1.11 (local form)]{Klop_1992}}]\label{fact:orthogonal}
Every orthogonal term rewriting system is confluent.
In a non-erasing orthogonal term rewriting system, a term is normalising if and only if it is strongly normalising.
\end{fact}

In what follows, we assume that every primitive combinator is non-erasing.
The \emph{leftmost-innermost reduction} $\toli$ is the deterministic reduction strategy that contracts the leftmost redex among those containing no proper subterm which is a redex \citep[Definition~2.2.3]{Klop_1992}.
Thus, in reducing $tu$, we first reduce $t$ to a normal form, then $u$ to a normal form, and finally contract the root if it is a redex.

The following is the analogue of \citep[Lemma~1.1]{Imamura_2026a} for $\Basis$--combinatory logic.

\begin{lemma}\label{lem:li}
For every $t\in\Terms_{\Basis}$ and $P\in\Nf_{\Basis}$, we have
\[
t\tow^{\ast} P\quad\Longleftrightarrow\quad t\toli^{\ast} P.
\]
In particular, $t$ is normalising if and only if its maximal leftmost-innermost reduction sequence is finite.
\end{lemma}

\begin{proof}
Suppose that $t\tow^{\ast} P$.
By \prettyref{fact:orthogonal}, $t$ is strongly normalising.
Hence its maximal leftmost-innermost reduction sequence terminates at a normal term $Q$.
By confluence, $P=Q$.
The converse is immediate.
\end{proof}

We write $N\paren{t}$ for the unique weak normal form of $t$ if it exists, and put $N\paren{t} := \bot$ otherwise.

\subsection{Fixed-point combinators and applicative structures}

A \emph{fixed-point combinator} is a closed term $Y$ satisfying $Yx\eqw x\paren{Yx}$ for a fresh variable symbol $x$.
Here and below, a term $t$ is \emph{$x$--free} if $x\notin\FV\paren{t}$.
For terms $t, u$ and $r \in \Nat$, we denote the $r$--fold application of $t$ on $u$ by $t^{r} u$, i.e.,
\[
t^{0}u := u, \qquad t^{r+1}u := t\paren{t^{r}u}.
\]

We recall the following result for the $\BMI$--fragment.

\begin{fact}[{\citep[Theorem~3.1]{Imamura_2026a}}]\label{fact:old}
Let $x$ be a variable symbol and $r\geq 1$.
For every $x$--free $\BMI$--term $Y$, we have $Yx\neqw x^{r}\paren{Yx}$.
\end{fact}

We recall the algebraic formulation of the problem in \citep{Imamura_2026b}.

\begin{definition}\label{def:algebra}
A \emph{total applicative structure}, or a \emph{magma}, is a non-empty set $A$ equipped with a binary operation $\ast$.
We often write $ab$ for $a\ast b$ and define $a^{r}b$ as for terms.
A \emph{$\Basis$--algebra} is a magma equipped with an interpretation of each $\X\in\Basis$ satisfying \eqref{eq:rule} as an identity.
For $r\geq1$, an element $\xi$ of a magma $A$ is called a \emph{$\Y_{r}$--element} if
\[
\xi a=a^{r}\paren{\xi a} \quad\text{for every }a\in A.
\]
A $\Y_{1}$--element is called a \emph{$\Y$--element}.
\end{definition}

In this terminology, \citep[Theorem~2.10]{Imamura_2026b} showed that the $\BMI$--algebra of $x$--traces has no $\Y_{r}$--element for any $r\geq1$.
The following observation explains how such an algebra can be used to prove \prettyref{fact:old}.

\begin{observation}\label{obs:transfer}
If some $\Basis$--algebra has no $\Y_{r}$--element, then $Yx\neqw x^{r}\paren{Yx}$ for every $x$--free $\Basis$--term $Y$.
\end{observation}

\begin{proof}
Suppose that $Yx\eqw x^{r}\paren{Yx}$.
Fix a valuation $\rho\colon\Vars\to A$ in a $\Basis$--algebra $A$ and denote its extension to terms by $\rho$.
For each $a\in A$ put $\rho_{a}:=\rho\sqbra{x\mapsto a}$.
Since $x\notin\FV\paren{Y}$, we have $\xi:=\rho\paren{Y}=\rho_{a}\paren{Y}$ and hence
\[
\xi a=\rho_{a}\paren{Yx}=\rho_{a}\paren{x^{r}\paren{Yx}}=a^{r}\paren{\xi a}.
\]
Thus $\xi$ is a $\Y_{r}$--element of $A$.
\end{proof}

\subsection{Two forms of reduction rules}\label{sec:forms}

The non-existence theorem in \prettyref{sec:trmain} concerns the following two forms of reduction rules.

\begin{enumerate}
\item[\textup{(U)}] $\X x\tow t_{\X}$, where $t_{\X}$ is any term built from $x$ alone.
\item[\textup{(R)}] For $n\geq2$,
\[
\X x_{1}\cdots x_{n}\tow x_{j_{1}}\paren{\cdots\paren{x_{j_{m}}x_{n}}\cdots},
\]
where $j_{1}\cdots j_{m}$ is a word over $\set{1,\ldots,n-1}$ in which all the letters occur, their first occurrences are in increasing order, and $j_{m}=n-1$.
The right-hand side is the right-associated product of $x_{j_{1}},\ldots,x_{j_{m}},x_{n}$, which for $m=1$ is $x_{1}x_{2}$.
\end{enumerate}

There is no restriction on the number of primitives of either form.
In particular, the parenthesisation on the right-hand side of each unary rule is arbitrary.

For example, $\M$ and $\I$ satisfy \textup{(U)}, and $\B$ satisfies \textup{(R)}.
The rule $\two fz\tow f\paren{fz}$ is of the form \textup{(R)}, whereas $\W fz\tow fzz$ duplicates the last argument and is not of this form.
The rule $\X fgz\tow f\paren{g\paren{f\paren{gz}}}$ gives an example in which two distinct arguments are duplicated.

\section{Generalised traces}\label{sec:trace}

From now on, we assume that every primitive combinator is proper as well as non-erasing.

\subsection{Word-valued weights}\label{sec:ruleword}

Let $\Vars^{\ast}$ be the set of all words over $\Vars$, with the empty word $\emp$.
The word $\vword\paren{t}$ of a term $t$ is defined by
\[
\vword\paren{x}=x,\qquad \vword\paren{\X}=\emp,\qquad \vword\paren{tu}=\vword\paren{t}\vword\paren{u}.
\]
We write $\Ord\paren{t}:=\abs{\vword\paren{t}}$ for the number of variable occurrences in $t$.
A \emph{word-valued weight} is a map $W\colon\Terms_{\Basis}\to\Vars^{\ast}$ satisfying $W\paren{x}=x$ and $W\paren{\X}=\emp$.
We call $\vword$ the ordinary weight.
To define a weight that accounts for partial applications, we examine the order in which the arguments on the right-hand side of a rule are evaluated.

Let $\X$ be a proper combinator with the reduction rule
\[
\X x_{1} \cdots x_{n} \tow t_{\X}.
\]
For terms built from $x_{1},\ldots,x_{n}$ alone, define a word over $\set{1,\ldots,n}$ by
\[
v\paren{x_{i}}=i,\qquad v\paren{x_{i}u}=i\,v\paren{u},\qquad v\paren{\paren{tu}w}=v\paren{tu}.
\]
Put $v_{\X}:=v\paren{t_{\X}}$.
If $t_{\X}$ is an application, $v_{\X}$ lists the indices of the variables preceding the first closing parenthesis in the fully parenthesised term, from left to right.
For example, $\paren{\paren{x_{1}x_{2}}x_{3}}$ and $\paren{x_{1}\paren{x_{2}x_{3}}}$ give $12$ and $123$, respectively.

For $\subst\paren{x_{j}}=u_{j}$ and $v_{\X}=i_{1}\cdots i_{m}$, leftmost-innermost evaluation of $\subst\paren{t_{\X}}$ starts by normalising $u_{i_{1}},\ldots,u_{i_{m}}$ in this order.
If any of these terms is non-normalising, the reduction continues indefinitely in the first such term.
Consider the following condition on each rule of arity $n$.
\begin{equation*}\tag{P}\label{eq:p}
v_{\X}\text{ begins with }1\,2\,\cdots\,n.
\end{equation*}
For $v_{\X}=i_{1}\cdots i_{m}$ put
\[
f_{j}:=\min\set{a\mid 1\leq a\leq m,\ i_{a}=j}\qquad\paren{1\leq j\leq n},
\]
with $\min\varnothing:=\infty$.
Condition \eqref{eq:p} is equivalent to $f_{j}=j$ for $1\leq j\leq n$ and therefore implies the following condition.
\begin{equation*}\tag{Q}\label{eq:q}
f_{1}<\cdots<f_{n}<\infty.
\end{equation*}
For instance,
\[
\begin{aligned}
\W x_{1}x_{2}&\tow \paren{\paren{x_{1}x_{2}}x_{2}}, &\qquad v_{\W}&=12,\\
\two x_{1}x_{2}&\tow \paren{x_{1}\paren{x_{1}x_{2}}}, & v_{\two}&=112.
\end{aligned}
\]
Thus $\W$ satisfies both conditions whereas $\two$ satisfies only \eqref{eq:q}.

Suppose that \eqref{eq:q} holds.
For $0\leq j<n$ put
\[
v_{\X,j}:=i_{1}\cdots i_{f_{j+1}-1}.
\]
In particular $v_{\X,0}=\emp$.
For a word $v$ of indices, let $\abs{v}_{i}$ denote the number of occurrences of $i$ in $v$.

\begin{definition}\label{def:weight}
Suppose that all rules satisfy \eqref{eq:q}.
Define $\wchar$ inductively by $\wchar\paren{x}=x$ and, for $0\leq j<n$,
\[
\wchar\paren{\X u_{1}\cdots u_{j}}
=\wchar\paren{u_{i_{1}}}\cdots\wchar\paren{u_{i_{l}}}
\qquad\paren{v_{\X,j}=i_{1}\cdots i_{l}}.
\]
For $j=0$ the empty product gives $\wchar\paren{\X}=\emp$.
For every other application set $\wchar\paren{tu}=\wchar\paren{t}\wchar\paren{u}$.
The numerical weight of $t$ is $\weight\paren{t}:=\abs{\wchar\paren{t}}$.
\end{definition}

In particular,
\begin{align}
\weight\paren{\X u_{1}\cdots u_{j}}&=\sum_{i=1}^{j}\abs{v_{\X,j}}_{i}\weight\paren{u_{i}} &&\paren{0\leq j<n},\label{eq:omega}\\
\weight\paren{tu}&=\weight\paren{t}+\weight\paren{u} &&\text{otherwise}.\notag
\end{align}
For example, $\wchar\paren{\two u}=\wchar\paren{u}^{2}$ and $\weight\paren{\two u}=2\weight\paren{u}$.
If every rule satisfies \eqref{eq:p}, then $v_{\X,j}=1\cdots j$ for every $0\leq j<n$, whence $\wchar=\vword$ and $\weight=\Ord$.

\subsection{Traces and tail equivalence}

Fix a word-valued weight $W$.
For a one-hole context $\Gamma$ put
\[
\ell_{W}\paren{\sqbra{-}}=\emp,\qquad
\ell_{W}\paren{\Gamma u}=\ell_{W}\paren{\Gamma},\qquad
\ell_{W}\paren{u\Gamma}=W\paren{u}\ell_{W}\paren{\Gamma}.
\]
Thus $\ell_{\vword}\paren{\Gamma}$ is the word of variables strictly to the left of the hole, read from left to right.
At a leftmost-innermost contraction all the left operands contributing to $\ell_{W}$ are normal.

\begin{definition}\label{def:trace}
Let $t$ be a non-normalising term.
For each $i\in\Nat$, let
\[
\Gamma_{i}\sqbra{\X_{i} u_{i,1}\cdots u_{i,n_{i}}} \toli \Gamma_{i}\sqbra{\subst_{i}\paren{t_{\X_{i}}}}
\]
be the $i$--th duplicative contraction in the leftmost-innermost reduction sequence of $t$, starting with $i=0$, where $\subst_{i}\paren{x_{j}}=u_{i,j}$ for $1\leq j\leq n_{i}$.
Put
\[
R_{i}:=\X_{i}u_{i,1}\cdots u_{i,n_{i}},\qquad
p_{i}^{W}:=\ell_{W}\paren{\Gamma_{i}},\qquad q_{i,j}:=\vword\paren{u_{i,j}}.
\]
The \emph{generalised trace} of $t$ with respect to $W$ is
\[
\tau^{W}\paren{t}:=
\paren{\paren{p_{i}^{W},\X_{i},\paren{q_{i,j}}_{j=1}^{n_{i}},\abs{W\paren{R_{i}}}}}_{i\in\Nat}.
\]
Under \eqref{eq:q}, we call $\tau^{\wchar}$ the \emph{weighted trace}.

The \emph{ordinary trace} of $t$ is defined by
\[
\tau\paren{t}:=\tau^{\vword}\paren{t}
=\paren{\paren{p_{i},\X_{i},\paren{q_{i,j}}_{j=1}^{n_{i}},c_{i}\paren{t}}}_{i\in\Nat},
\qquad p_{i}:=p_{i}^{\vword},
\]
where $c_{i}\paren{t}$ denotes the total argument length at the $i$--th duplicative contraction:
\[
c_{i}\paren{t}:=\sum_{j=1}^{n_{i}}\abs{q_{i,j}}
=\sum_{j=1}^{n_{i}}\Ord\paren{u_{i,j}}=\Ord\paren{R_{i}}.
\]
Since the last coordinate $c_{i}\paren{t}$ is uniquely determined by the third coordinate $\paren{q_{i,j}}_{j=1}^{n_{i}}$, we abbreviate the $i$--th entry to $\paren{p_{i},\X_{i},\paren{q_{i,j}}_{j=1}^{n_{i}}}$, or to $\paren{p_{i},\X_{i},q_{i}}$ if $n_{i}=1$, with $q_{i}:=q_{i,1}$.
\end{definition}

In the $\BMI$--fragment, the $x$--trace introduced in \citep{Imamura_2026a} is recovered from the ordinary trace by
\[
\tau\paren{t}=\paren{\paren{p_{i},\M,q_{i}}}_{i\in\Nat}
\longmapsto
\tau_{x}\paren{t}=\paren{\paren{\abs{p_{i}}_{x},\abs{q_{i}}_{x}}}_{i\in\Nat}.
\]
Thus the ordinary trace determines the $x$--traces for all $x\in\Vars$ simultaneously and retains the order of variable occurrences in each prefix and argument.

\begin{example}\label{exa:finite}
Let $\D u\tow \paren{uu}u$ and put $A:=\B x\M$.
Since
\[
\D A\toli \paren{AA}A,\qquad AA\toli x\paren{\M A}\toli x\paren{AA},
\]
we have
\[
\tau\paren{\D A}_{0}=\paren{\emp,\D,x},\qquad \tau\paren{\D A}_{i}=\paren{x^{i},\M,x}\quad\paren{i\geq1}.
\]
Here $x^{i}$ in a word denotes the $i$--fold concatenation.
The contraction of $\D$ occurs only once.
\end{example}

\begin{definition}\label{def:tail}
For two sequences $\alpha$ and $\beta$, we write $\alpha\tail\beta$ if there exist $i,j\in\Nat$ such that $\alpha_{i+k}=\beta_{j+k}$ for all $k\in\Nat$.
We call this relation \emph{tail equivalence} and denote the class of $\alpha$ by $\tailclass{\alpha}$.
For $v\in\Vars^{\ast}$ and $\alpha_{i}=\paren{p_{i},\X_{i},\mathbf{q}_{i},d_{i}}$, with $\mathbf{q}_{i}=\paren{q_{i,j}}_{j=1}^{n_{i}}$, put
\[
\paren{S_{v}\alpha}_{i}:=\paren{vp_{i},\X_{i},\mathbf{q}_{i},d_{i}}.
\]
This induces the map $S_{v}\tailclass{\alpha}:=\tailclass{S_{v}\alpha}$ on tail equivalence classes.
Define
\[
\Tr^{W}\paren{t}:=
\begin{cases}
N\paren{t},&\text{if $t$ is normalising},\\
\tailclass{\tau^{W}\paren{t}},&\text{otherwise}.
\end{cases}
\]
The two sets of values are taken to be disjoint.
\end{definition}

The integers $i$ and $j$ in \prettyref{def:tail} are common to all duplicative primitive combinators.
We write $\Tr=\Tr^{\vword}$.

\begin{proposition}\label{prop:app}
For $t,u\in\Terms_{\Basis}$ we have
\[
\Tr^{W}\paren{tu}=
\begin{cases}
\Tr^{W}\paren{t},&N\paren{t}=\bot,\\
S_{W\paren{P}}\Tr^{W}\paren{u},&N\paren{t}=P\ne\bot,\ N\paren{u}=\bot,\\
\Tr^{W}\paren{PQ},&N\paren{t}=P\ne\bot,\ N\paren{u}=Q\ne\bot.
\end{cases}
\]
\end{proposition}

\begin{proof}
If $N\paren{t}=\bot$, the reduction of $tu$ takes place entirely in $t$, so $\tau^{W}\paren{tu}=\tau^{W}\paren{t}$.
If $N\paren{t}=P\ne\bot$ and $N\paren{u}=\bot$, then $tu\toli^{\ast}Pu$ and hence
\[
\tau^{W}\paren{tu}\tail\tau^{W}\paren{Pu}=S_{W\paren{P}}\tau^{W}\paren{u}.
\]
If $N\paren{t}=P\ne\bot$ and $N\paren{u}=Q\ne\bot$, then $tu\toli^{\ast}Pu\toli^{\ast}PQ$.
This proves the formula, whose right-hand side depends only on $\Tr^{W}\paren{t}$ and $\Tr^{W}\paren{u}$.
\end{proof}

\subsection{Invariance under weak equivalence}

\begin{theorem}\label{thm:weighted}
Suppose that every rule satisfies \eqref{eq:q}.
If $W$ satisfies
\begin{equation}\label{eq:normalweight}
W\paren{\X P_{1}\cdots P_{j}}=W\paren{P_{i_{1}}}\cdots W\paren{P_{i_{l}}}
\qquad\paren{v_{\X,j}=i_{1}\cdots i_{l}}
\end{equation}
for all normal $P_{1},\ldots,P_{j}$ and $0\leq j<n$, then $\Tr^{W}$ is invariant under weak equivalence.
In particular, $\Tr^{\wchar}$ is invariant under weak equivalence.
\end{theorem}

\begin{proof}
By \prettyref{prop:app}, equality of $\Tr^{W}$ is preserved by application in either argument.
It therefore suffices to prove $\Tr^{W}\paren{R}=\Tr^{W}\paren{R'}$ for every instance
\[
R=\X u_{1}\cdots u_{n}\tow R'=\subst\paren{t_{\X}},\qquad
\subst\paren{x_{i}}=u_{i}\quad\paren{1\leq i\leq n}.
\]
Put $P_{i}:=N\paren{u_{i}}$.
If $P_{i}\ne\bot$ for all $i$, take $\subst'\paren{x_{i}}=P_{i}$ for $1\leq i\leq n$.
Then
\[
\Tr^{W}\paren{R}=\Tr^{W}\paren{\X P_{1}\cdots P_{n}}
=\Tr^{W}\paren{\subst'\paren{t_{\X}}}=\Tr^{W}\paren{R'}.
\]
The first and last equalities follow from \prettyref{prop:app}.
The middle equality follows from the leftmost-innermost contraction at the root, which preserves the normal form if one exists and otherwise removes at most the first trace entry.

Otherwise let $j+1=\min\set{i\mid P_{i}=\bot}$ and write $v_{\X,j}=i_{1}\cdots i_{l}$.
By \eqref{eq:q}, evaluation of $R'$ reaches $u_{j+1}$ after normalising $u_{i_{1}},\ldots,u_{i_{l}}$ in this order.
As no application in $t_{\X}$ closes before this occurrence of $x_{j+1}$, we get
\begin{align*}
\Tr^{W}\paren{R}&=S_{W\paren{\X P_{1}\cdots P_{j}}}\Tr^{W}\paren{u_{j+1}},\\
\Tr^{W}\paren{R'}&=S_{W\paren{P_{i_{1}}}\cdots W\paren{P_{i_{l}}}}\Tr^{W}\paren{u_{j+1}}.
\end{align*}
The prefixes agree by \eqref{eq:normalweight}.
\end{proof}

\begin{proposition}\label{prop:necessary}
Suppose that $\Basis$ contains a unary duplicative primitive $\D$.
If $\Tr^{W}$ is invariant under weak equivalence, every rule satisfies \eqref{eq:q} and $W$ satisfies \eqref{eq:normalweight}.
\end{proposition}

\begin{proof}
Put $\Omega:=\D\D$.
Every reduct of $\Omega$ is built from at least two copies of $\D$ alone and hence contains $\D\D$.
Thus $\Omega$ is non-normalising.
The only normal subterms of any reduct of $\Omega$ are copies of $\D$.
Since $W\paren{\D}=\emp$, every prefix word of $\tau^{W}\paren{\Omega}$ is empty.
Consequently $v\mapsto S_{v}\Tr^{W}\paren{\Omega}$ is injective.

Suppose that \eqref{eq:q} fails for a primitive $\X$ of arity $n$.
List the indices $j$ with $f_{j}<\infty$ as $a_{1},\ldots,a_{k}$ so that $f_{a_{1}}<\cdots<f_{a_{k}}$.
Let $i\leq n$ be least such that $a_{1}\cdots a_{k}$ does not begin with $1\cdots i$.
If $i\leq k$, then $a_{i}>i$.
For a fresh variable $y$ take
\[
\subst\paren{x_{l}}=u_{l}:=
\begin{cases}
y\Omega,&l=i,\\
\Omega,&i\leq k\ \text{and }l=a_{i},\\
\D,&\text{otherwise}
\end{cases}
\qquad\paren{1\leq l\leq n}.
\]
For $R=\X u_{1}\cdots u_{n}$ and $R'=\subst\paren{t_{\X}}$ put $v=W\paren{\X u_{1}\cdots u_{i-1}}y$.
If $i>k$, the first closing parenthesis in $t_{\X}$ ends an application which becomes $\D\D$ under $\subst$.
If $i\leq k$, evaluation of $R'$ enters $u_{a_{i}}=\Omega$.
In either case all preceding arguments in $R'$ are $\D$, so
\[
\Tr^{W}\paren{R}=S_{v}\Tr^{W}\paren{\Omega}
\ne\Tr^{W}\paren{\Omega}=\Tr^{W}\paren{R'},
\]
contrary to $R\tow R'$ and invariance.

Finally, fix a primitive $\X$ of arity $n$, an integer $0\leq j<n$ and normal terms $P_{1},\ldots,P_{j}$.
Take
\[
\subst\paren{x_{i}}=u_{i}:=
\begin{cases}
P_{i},&1\leq i\leq j,\\
\Omega,&i=j+1,\\
\D,&j+1<i\leq n.
\end{cases}
\]
The two prefixes in the proof of \prettyref{thm:weighted} must now give the same translate of $\Tr^{W}\paren{\Omega}$.
Injectivity gives \eqref{eq:normalweight}.
\end{proof}

\begin{theorem}\label{thm:trace}
If \eqref{eq:p} holds for every primitive combinator, then $\Tr\paren{t}=\Tr\paren{u}$ whenever $t\eqw u$.
Conversely, if there is a non-normalising term, this condition is necessary.
\end{theorem}

\begin{proof}
Under \eqref{eq:p}, the ordinary weight satisfies \eqref{eq:normalweight}, so sufficiency follows from \prettyref{thm:weighted}.

Conversely, suppose that there is a non-normalising term.
We first choose \emph{closed} normal terms $U,V$ such that $\Omega:=UV$ is non-normalising.
Indeed, substitute a fixed primitive combinator for every variable symbol in an infinite reduction sequence.
Such a primitive exists, and closure under substitution gives an infinite reduction sequence of closed terms.
By \prettyref{fact:orthogonal}, its initial term is non-normalising.
Take a non-normalising subterm $uv$ of least size and put $U:=N\paren{u}\ne\bot$ and $V:=N\paren{v}\ne\bot$.
Then $uv\toli^{\ast}UV=\Omega$, so $N\paren{\Omega}=\bot$.
Since $\Omega$ is closed, every prefix word of $\tau\paren{\Omega}$ is empty.

Suppose that \eqref{eq:p} fails at a primitive combinator $\X$.
Let $i\leq n$ be least such that $v_{\X}$ does not begin with $1\cdots i$.
Choose distinct fresh variables $y,z_{1},\ldots,z_{n}$ and put $\subst\paren{x_{j}}=z_{j}$ unless otherwise specified.
In each case consider the contraction
\[
R=\subst\paren{\X x_{1}\cdots x_{n}}\tow R'=\subst\paren{t_{\X}}.
\]

\begin{enumerate}
\item If $\abs{v_{\X}}=i-1$, then $i\geq3$ and the first closing parenthesis in $t_{\X}$ ends the subterm $\paren{x_{i-2}x_{i-1}}$.
Take
\[
\subst\paren{x_{i-2}}=U,\qquad \subst\paren{x_{i-1}}=V,\qquad \subst\paren{x_{i}}=y\Omega.
\]
Evaluation of $R$ enters $\Omega$ in $y\Omega$, whereas evaluation of $R'$ enters $UV$ before reaching $y\Omega$.
Since $\vword\paren{U}=\vword\paren{V}=\emp$ and $UV=\Omega$, we have
\[
\tau\paren{R}=S_{z_{1}\cdots z_{i-3}y}\tau\paren{\Omega},\qquad \tau\paren{R'}=S_{z_{1}\cdots z_{i-3}}\tau\paren{\Omega}.
\]
\item Otherwise the $i$--th letter of $v_{\X}$ differs from $i$.
Take $\subst\paren{x_{i}}=\Omega$ and write
\[
\vword\paren{t_{\X}}=x_{a_{1}}\cdots x_{a_{k}}x_{i}w',\qquad a_{j}\ne i\quad\paren{1\leq j\leq k}.
\]
None of the first $i$ letters of $v_{\X}$ is $i$, so $k\geq i$.
Since all subterms preceding the first copy of $\Omega$ in $R'$ consist of variables alone, we have
\[
\tau\paren{R}=S_{z_{1}\cdots z_{i-1}}\tau\paren{\Omega},\qquad \tau\paren{R'}=S_{z_{a_{1}}\cdots z_{a_{k}}}\tau\paren{\Omega}.
\]
\end{enumerate}

In both cases the lengths of the prefix words are constant and different on the two sides.
Hence $\tau\paren{R}\nottail\tau\paren{R'}$.
\end{proof}

\begin{example}\label{exa:failure}
In $\BMI+\two$ the rule for $\two$ satisfies \eqref{eq:q} but fails \eqref{eq:p}, since $v_{\two}=112$.
Put $\Omega:=\M\M$.
For the contraction $\two x\Omega\tow x\paren{x\Omega}$ we have, for every $i\in\Nat$,
\begin{align*}
\tau\paren{\two x\Omega}_{i}&=\paren{x,\M,\emp}\ne\paren{xx,\M,\emp}=\tau\paren{x\paren{x\Omega}}_{i},\\
\tau^{\wchar}\paren{\two x\Omega}_{i}&=\paren{xx,\M,\emp,0}=\tau^{\wchar}\paren{x\paren{x\Omega}}_{i}.
\end{align*}
\end{example}

\section{The algebra of generalised traces}\label{sec:trmain}

\subsection{Application and the defining identities}

Let $\At^{W}$ be the image of $\Tr^{W}$, with $\At:=\At^{\vword}$.
By \prettyref{prop:app}, the operation
\[
\Tr^{W}\paren{t}\ast\Tr^{W}\paren{u}:=\Tr^{W}\paren{tu}
\]
makes $\At^{W}$ a magma.
Here we take only those trace classes which are realised by terms (cf.~\citep[Definition~2.5]{Imamura_2026b}).
In particular, the homomorphism $\Tr^{W}\colon\Terms_{\Basis}\to\At^{W}$ is surjective.
Interpreting $\X$ by $\Tr^{W}\paren{\X}$, we obtain a $\Basis$--algebra if and only if $\Tr^{W}$ is invariant under $\eqw$.
Indeed, for any valuation $\rho\colon\Vars\to\At^{W}$, choose a substitution $\subst$ with $\Tr^{W}\paren{\subst\paren{x}}=\rho\paren{x}$ for every $x\in\Vars$.
Then $\rho\paren{t}=\Tr^{W}\paren{\subst\paren{t}}$ for every $t\in\Terms_{\Basis}$, so invariance implies the defining identities.
Conversely, if $\At^{W}$ satisfies these identities, the valuation $x\mapsto x$ gives $\Tr^{W}\paren{t}=\Tr^{W}\paren{u}$ whenever $t\eqw u$.

\begin{example}\label{exa:W}
Condition \eqref{eq:p} holds for $\B,\M,\I$ and $\W$.
However, in the $\BWI$--fragment put $D:=\B\W\B$ and $Y:=\B\paren{\W\I}D$ as in \citep[Section~6.1]{Imamura_2026b}.
Then $Dfz\tow^{\ast} f\paren{zz}$ and $Yx\tow^{\ast} Dx\paren{Dx}\tow^{\ast} x\paren{Dx\paren{Dx}}\eqw x\paren{Yx}$.
Thus invariance of the trace alone does not exclude a $\Y$--element.
\end{example}

For the rest of this section every rule is of the form \textup{(U)} or \textup{(R)}.
All these rules satisfy \eqref{eq:q}.
We first establish a property of leftmost-innermost reduction that is independent of the weight.

\subsection{A subsequence of unary duplicative contractions}

We say that a term \emph{ends in $x$} if its last symbol after deletion of the parentheses is $x$.
Every rule of the form \textup{(U)} or \textup{(R)} preserves this property.
Moreover, by non-erasure,
\[
\abs{tu}_{x}=\abs{t}_{x}+\abs{u}_{x},\qquad t\tow u\ \Longrightarrow\ \abs{t}_{x}\leq\abs{u}_{x}.
\]
The condition $j_{m}=n-1$ is used in the following lemma.

\begin{lemma}\label{lem:descent}
Let $U,V$ be normal terms and suppose that $UV$ is non-normalising.
There exist a context $\Gamma$, a unary duplicative primitive $\D$ and a normal term $A$ such that $N\paren{\D A}=\bot$ and
\[
UV\toli^{\ast}\Gamma\sqbra{\D A}\toli\Gamma\sqbra{\subst\paren{t_{\D}}},\qquad \subst\paren{x_{1}}=A.
\]
If $V$ ends in $x$, we can choose $A$ ending in $x$ and satisfying
\[
\abs{A}_{x}\geq
\begin{cases}
\abs{V}_{x}+1,&\text{if $U$ ends in $x$},\\
\abs{V}_{x},&\text{otherwise}.
\end{cases}
\]
\end{lemma}

\begin{proof}
We argue by induction on the size of $U$.
Since $U$ and $V$ are normal, $UV$ is a redex.
For a unary duplicative primitive we may take $A=V$.
The identity rule would give the normal term $V$.

It remains to consider $U=\X u_{1}\cdots u_{n-1}$ for a rule of the form \textup{(R)}.
After the root contraction put $W_{0}:=V$ and compute
\[
W_{l}:=N\paren{u_{j_{m-l+1}}W_{l-1}}\qquad\paren{1\leq l\leq m}
\]
until the first index $l^{\ast}$ with $W_{l^{\ast}}=\bot$.
Such an index exists, since otherwise $UV$ would be normalising.
The induction hypothesis applies to $u_{j_{m-l^{\ast}+1}}W_{l^{\ast}-1}$, since $u_{j_{m-l^{\ast}+1}}$ is a proper subterm of $U$.

Suppose that $V$ ends in $x$.
Then every $W_{l}$ with $0\leq l<l^{\ast}$ ends in $x$, and
\[
\abs{W_{l}}_{x}\geq\abs{u_{j_{m-l+1}}}_{x}+\abs{W_{l-1}}_{x}\geq\abs{W_{l-1}}_{x}\qquad\paren{1\leq l<l^{\ast}}.
\]
By the induction hypothesis, we may choose $A$ ending in $x$ with $\abs{A}_{x}\geq\abs{W_{l^{\ast}-1}}_{x}\geq\abs{V}_{x}$.

Suppose also that $U$ ends in $x$.
Then $u_{j_{m}}=u_{n-1}$ ends in $x$.
If $l^{\ast}=1$, the induction hypothesis applied to $u_{n-1}V$ gives $\abs{A}_{x}\geq\abs{V}_{x}+1$.
If $l^{\ast}>1$, then
\[
\abs{A}_{x}\geq\abs{W_{l^{\ast}-1}}_{x}\geq\abs{W_{1}}_{x}\geq\abs{u_{n-1}}_{x}+\abs{V}_{x}\geq\abs{V}_{x}+1.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:subsequence}
Let $P$ be normal and let $x$ be a variable symbol.
If $Px$ is non-normalising, then its leftmost-innermost reduction sequence contains a subsequence of unary duplicative contractions with redexes $\D_{j} A_{j}$ $\paren{j\in\Nat}$ such that each $A_{j}$ ends in $x$ and
\[
N\paren{\D_{j} A_{j}}=\bot,\qquad \abs{A_{j+1}}_{x}\geq\abs{A_{j}}_{x}+1\qquad\paren{j\in\Nat}.
\]
In particular, $\abs{A_{j}}_{x}\geq j+1$ for every $j\in\Nat$.
\end{proposition}

\begin{proof}
By \prettyref{lem:descent}, we reach a non-normalising redex $\D A$ with $A$ normal and ending in $x$.
Its contractum is a non-normalising term built from copies of $A$.
Starting with this term, descend from a non-normalising product $uv$ to
\[
\begin{cases}
u,&N\paren{u}=\bot,\\
v,&N\paren{u}\ne\bot,\ N\paren{v}=\bot,
\end{cases}
\]
normalising $u$ first in the second case.
Since each descent is to a proper subterm and $A$ is normal, we eventually reach $uv$ with $U:=N\paren{u}\ne\bot$ and $V:=N\paren{v}\ne\bot$.
Then
\[
uv\toli^{\ast}UV,\qquad N\paren{UV}=\bot.
\]
Both $U$ and $V$ end in $x$, and $\min\set{\abs{U}_{x},\abs{V}_{x}}\geq\abs{A}_{x}$.
Applying \prettyref{lem:descent} to $UV$, we reach a later non-normalising redex $\D' A'$ such that $A'$ ends in $x$ and
\[
\abs{A'}_{x}\geq\abs{V}_{x}+1\geq\abs{A}_{x}+1.
\]
The primitive $\D'$ need not coincide with $\D$.
Iterating the construction gives the required subsequence.
\end{proof}

\subsection{Non-existence of fixed-point combinators}

\begin{theorem}\label{thm:trmain}
Suppose that every rule is of the form \textup{(U)} or \textup{(R)}.
For any word-valued weight $W$, the magma $\At^{W}$ satisfies
\[
\paren{\forall b\in\At^{W}}\paren{\exists c\in\At^{W}}\paren{\forall r\geq1}
\quad b\ast c\ne c^{r}\paren{b\ast c}.
\]
In particular, $\At^{W}$ has no $\Y_{r}$--element for any $r\geq1$.
\end{theorem}

\begin{proof}
Suppose first that $b$ is represented by a non-normalising term.
By \prettyref{prop:app}, $b$ is a left zero.
As in the proof of \prettyref{thm:trace}, there are normal terms $U,V$ such that $UV$ is non-normalising.
By \prettyref{lem:descent}, there is a unary duplicative primitive $\D$.
As in the proof of \prettyref{prop:necessary}, the traces of $\D\D$ and $x\paren{\D\D}$ have constant prefix words $\emp$ and $x$, respectively.
Their classes are distinct left zeros, so we can choose a left zero $c\ne b$.
Then
\[
b\ast c=b\ne c=c^{r}\paren{b\ast c}\qquad\paren{r\geq1}.
\]

Now let $b=P$ be normal and take $c=x$ for a variable symbol $x$.
If $N\paren{Px}=Q\ne\bot$, then $P\ast x=Q\ne x^{r}Q$ for every $r\geq1$.
Otherwise the identity $P\ast x=x^{r}\paren{P\ast x}$ would give
\[
\tau^{W}\paren{Px}\tail S_{x^{r}}\tau^{W}\paren{Px}
\]
by \prettyref{prop:app}, since $W\paren{x}=x$.
Comparing prefix words and total argument lengths, we find $a,d\in\Nat$ such that for every $l\in\Nat$,
\[
p_{a+l}^{W}=x^{r}p_{d+l}^{W},\qquad c_{a+l}\paren{Px}=c_{d+l}\paren{Px}.
\]
At the indices $i_{j}$ of the contractions selected in \prettyref{prop:subsequence}, we have
\[
c_{i_{j}}\paren{Px}=\Ord\paren{A_{j}}\geq\abs{A_{j}}_{x}\geq j+1.
\]
Hence the sequence of total argument lengths is unbounded.
If $a\ne d$, the second equality makes this sequence eventually periodic with period $\abs{a-d}$ and hence bounded, a contradiction.
If $a=d$, the first equality gives $\abs{p_{a}^{W}}=r+\abs{p_{a}^{W}}$, again a contradiction.
\end{proof}

\begin{theorem}\label{thm:main}
Suppose that every rule is of the form \textup{(U)} or \textup{(R)}.
Then $\At^{\wchar}$ is a $\Basis$--algebra with no $\Y_{r}$--element for any $r\geq1$.
For every $x$--free term $Y$ and every $r\geq1$ we have
\[
Yx\neqw x^{r}\paren{Yx}.
\]
In particular, there exists no fixed-point combinator in $\Basis$--combinatory logic.
\end{theorem}

\begin{proof}
By \prettyref{thm:weighted}, $\Tr^{\wchar}$ is invariant under weak equivalence, so $\At^{\wchar}$ satisfies the defining identities.
Apply \prettyref{thm:trmain} with $W=\wchar$ and then \prettyref{obs:transfer}.
\end{proof}

\begin{corollary}\label{cor:trfpc}
If all rules of the form \textup{(R)} are non-duplicative, the ordinary trace magma $\At$ is itself a $\Basis$--algebra without $\Y_{r}$--elements for any $r\geq1$.
If a non-normalising term exists, this condition is necessary for $\At$ to be a $\Basis$--algebra.
\end{corollary}

\begin{proof}
For a rule of the form \textup{(R)}, we have $v_{\X}=j_{1}\cdots j_{m} n$.
Hence it satisfies \eqref{eq:p} precisely when $j_{1}\cdots j_{m}=1\cdots\paren{n-1}$.
Every rule of the form \textup{(U)} satisfies \eqref{eq:p}.
The assertions follow from \prettyref{thm:trace} and \prettyref{thm:trmain}.
\end{proof}

\begin{example}\label{exa:extensions}
The ordinary trace suffices for $\BMI$ extended by either or both of the rules
\[
\D u\tow\paren{uu}u,\qquad \X fghz\tow f\paren{g\paren{hz}}.
\]
Now adjoin to $\BMI$ any of the primitives
\[
\Church{k}fz\tow f^{k}z\quad\paren{k\geq2},\qquad
\E fgz\tow f\paren{g\paren{f\paren{gz}}}.
\]
Their words in \textup{(R)} are $1^{k}$ and $1212$, respectively.
Since $\Omega:=\M\M$ is non-normalising, \prettyref{cor:trfpc} implies that $\At$ fails to be a $\Basis$--algebra in each case.

\prettyref{exa:failure} gives the counterexample for $\two$.
For $\E$, take distinct variables $x,y$ and put $b:=\Tr\paren{\Omega}$ and $b':=\Tr^{\wchar}\paren{\Omega}$.
Since $\vword\paren{\E xy}=xy$ and $\wchar\paren{\E xy}=xyxy$, the two magmas give
\begin{align*}
\paren{\paren{\E\ast x}\ast y}\ast b&=S_{xy}b\ne S_{xyxy}b=x\ast\paren{y\ast\paren{x\ast\paren{y\ast b}}},\\
\paren{\paren{\E\ast x}\ast y}\ast b'&=S_{xyxy}b'=x\ast\paren{y\ast\paren{x\ast\paren{y\ast b'}}}.
\end{align*}
The inequality holds because every prefix word of $\tau\paren{\Omega}$ is empty.
By \prettyref{thm:main}, even if we adjoin all these primitives simultaneously, $\At^{\wchar}$ is a $\Basis$--algebra with no $\Y_{r}$--element for any $r\geq1$.
\end{example}

\section{Spectral zeta functions and duplication}\label{sec:zeta}

\subsection{Heights and spectral zeta functions}

Throughout this section we assume \eqref{eq:q}.
We associate a sequence of non-negative integers with the trace $\tau^{\wchar}\paren{t}$ by adding the length of each prefix word to the weight of the corresponding redex.

\begin{definition}\label{def:height}
For a one-hole context $\Gamma$ put $L_{\weight}\paren{\Gamma}:=\abs{\ell_{\wchar}\paren{\Gamma}}$.
For the $i$--th duplicative contraction $\Gamma_{i}\sqbra{R_{i}}\toli\Gamma_{i}\sqbra{R'_{i}}$ of a non-normalising term $t$, define its \emph{height} by
\[
h_{i}^{\weight}\paren{t}:=\abs{p_{i}^{\wchar}}+\weight\paren{R_{i}}=L_{\weight}\paren{\Gamma_{i}}+\weight\paren{R_{i}}.
\]
Write $h^{\weight}\paren{t}:=\paren{h_{i}^{\weight}\paren{t}}_{i\in\Nat}$.
For any sequence $h=\paren{h_{i}}_{i\in\Nat}$ in $\Nat$, the \emph{multiplicity} of $n\in\Nat$ and the \emph{support} of $h$ are given by
\[
m_{h}\paren{n}:=\#\set{i\in\Nat\mid h_{i}=n},\qquad \supp\paren{h}:=\set{n\in\Nat\mid m_{h}\paren{n}>0}.
\]
The spectrum is \emph{locally finite} if $m_{h}\paren{n}<\infty$ for every $n$.
\end{definition}

Thus $L_{\weight}\paren{\Gamma}$ sums $\weight\paren{u}$ over the applications $uv$ in $\Gamma$ for which the hole occurs in $v$.
Under \eqref{eq:p} we have $\weight=\Ord$, so the height counts the variable occurrences to the left of or in the redex.

For $a>0$ the spectral zeta function of $h$ with parameter $a$ is given by
\begin{equation}\label{eq:zeta}
\zeta_{h}\paren{s,a}:=\sum_{i\geq0}\paren{a+h_{i}}^{-s}
=\sum_{n\geq0}\frac{m_{h}\paren{n}}{\paren{a+n}^{s}}
\end{equation}
in the half-plane of absolute convergence, if any (cf.~\citealp[Equation~(3.1)]{Voros_1992}).
The abscissa of absolute convergence is independent of $a>0$, since $\paren{a+n}/\paren{b+n}\to1$ as $n\to\infty$ for any $a,b>0$.
For $h_{i}=i$ we obtain the Hurwitz zeta function
\[
\Hurwitz\paren{s,a}=\sum_{n\geq0}\paren{a+n}^{-s}\qquad\paren{\repart s>1}.
\]
For $0<a\leq1$, it extends meromorphically to the whole $s$--plane, with a single simple pole at $s=1$ of residue $1$ \citep[Theorem~12.4]{Apostol_1976}.
The identity $\Hurwitz\paren{s,a+1}=\Hurwitz\paren{s,a}-a^{-s}$ gives the same assertion for every $a>0$.

An infinite multiplicity precludes convergence of \eqref{eq:zeta} for every $s$.
For instance, in the $\BMI$--fragment every contraction of $\M\M$ has height zero.
Even local finiteness does not ensure convergence, as the multiplicities $m_{h}\paren{n}=2^{n}$ show.

\begin{definition}\label{def:regular}
For $q\in\Complex$ with $\abs{q}<1$ and $m\in\Nat\cup\set{\infty}$, put
\[
\sqbra{m}_{q}:=\sum_{0\leq j<m}q^{j},\qquad
Z_{h}\paren{s,a;q}:=\sum_{n\geq0}\frac{\sqbra{m_{h}\paren{n}}_{q}}{\paren{a+n}^{s}}.
\]
We call $Z_{h}$ the \emph{regularised spectral zeta function} of $h$.
For a non-normalising term $t$, write
\[
\zeta_{t}^{\weight}:=\zeta_{h^{\weight}\paren{t}},\qquad Z_{t}^{\weight}:=Z_{h^{\weight}\paren{t}},
\]
omitting $\weight$ when it is clear from the context.
\end{definition}

In particular, $\sqbra{0}_{q}=0$ and $\sqbra{\infty}_{q}=1/\paren{1-q}$.
For $\sigma:=\repart s>1$ we have
\[
\sum_{n\geq0}\frac{\sqbra{m_{h}\paren{n}}_{\abs{q}}}{\paren{a+n}^{\sigma}}
\leq\frac{\Hurwitz\paren{\sigma,a}}{1-\abs{q}}.
\]
If \eqref{eq:zeta} converges absolutely, dominated convergence gives
\[
\lim_{q\uparrow1}Z_{h}\paren{s,a;q}=\zeta_{h}\paren{s,a}.
\]

\begin{corollary}\label{cor:analytic}
Let $t\eqw u$ be non-normalising.
For fixed $a>0$ and $\abs{q}<1$, the difference $Z_{t}^{\weight}\paren{s,a;q}-Z_{u}^{\weight}\paren{s,a;q}$ extends to an entire function of $s$.
The spectrum of $t$ is locally finite if and only if that of $u$ is.
If both are locally finite, the abscissae of absolute convergence of $\zeta_{t}^{\weight}$ and $\zeta_{u}^{\weight}$ coincide, possibly with value $+\infty$.
If the common half-plane of absolute convergence is non-empty, $\zeta_{t}^{\weight}\paren{s,a}-\zeta_{u}^{\weight}\paren{s,a}$ also extends to an entire function of $s$.
Whenever the difference extends to an entire function, any meromorphic continuation of one function gives a continuation of the other with the same poles and principal parts.
\end{corollary}

\begin{proof}
By \prettyref{thm:weighted} and \prettyref{def:height}, $h^{\weight}\paren{t}\tail h^{\weight}\paren{u}$.
Deleting finite initial segments leaves the infinite multiplicities unchanged and affects only finitely many finite multiplicities.
Writing $m_{t}:=m_{h^{\weight}\paren{t}}$ and similarly for $u$, put $E:=\set{n\in\Nat\mid m_{t}\paren{n}\ne m_{u}\paren{n}}$.
For $\repart s>1$ we have
\[
Z_{t}^{\weight}\paren{s,a;q}-Z_{u}^{\weight}\paren{s,a;q}
=\sum_{n\in E}\frac{\sqbra{m_{t}\paren{n}}_{q}-\sqbra{m_{u}\paren{n}}_{q}}{\paren{a+n}^{s}}.
\]
For locally finite spectra the ordinary series likewise differ in only finitely many coefficients.
The corresponding finite sums are entire in $s$.
\end{proof}

\subsection{Coefficients of the regularised spectral zeta function}

Let $\coeff{j}$ denote extraction of the coefficient of $q^{j}$ at $q=0$.
Absolute convergence for $\repart s>1$ and $\abs{q}<1$ gives
\begin{equation}\label{eq:coeff}
\begin{aligned}
Z_{h}\paren{s,a;q}&=\sum_{j\geq0}q^{j}\sum_{m_{h}\paren{n}>j}\paren{a+n}^{-s},\\
\coeff{j}Z_{h}\paren{s,a;q}&=\sum_{m_{h}\paren{n}>j}\paren{a+n}^{-s}.
\end{aligned}
\end{equation}
Thus the constant term counts each height in $\supp\paren{h}$ once, and the coefficient of $q$ counts just the heights occurring at least twice.
By the proof of \prettyref{cor:analytic}, each coefficient changes by a finite sum under weak equivalence and hence its principal parts are invariant whenever defined.

\begin{proposition}\label{prop:coeff}
Fix $a>0$ and $j\in\Nat$.
The function $\coeff{j}Z_{h}\paren{s,a;q}$ extends to an entire function of $s$ if and only if the set $\set{n\in\Nat\mid m_{h}\paren{n}>j}$ is finite.
For any $0<q_{1}<q_{2}<1$, the difference
\[
Z_{h}\paren{s,a;q_{2}}-Z_{h}\paren{s,a;q_{1}}
\]
extends to an entire function of $s$ if and only if $\set{n\in\Nat\mid m_{h}\paren{n}\geq2}$ is finite.
\end{proposition}

\begin{proof}
Both functions have the form $\sum_{n\geq0}b_{n}\paren{a+n}^{-s}$ with bounded non-negative coefficients.
In the first case $b_{n}$ is the indicator of $m_{h}\paren{n}>j$.
In the second case $b_{n}=0$ for $m_{h}\paren{n}\leq1$, while
\[
b_{n}=\sqbra{m_{h}\paren{n}}_{q_{2}}-\sqbra{m_{h}\paren{n}}_{q_{1}}\geq q_{2}-q_{1}
\quad\text{for }m_{h}\paren{n}\geq2,
\]
including $m_{h}\paren{n}=\infty$.

Finite sums are entire.
Conversely, suppose that $D\paren{s}:=\sum_{n\geq1}b_{n}\paren{a+n}^{-s}$ extends to an entire function, where we have omitted the entire term $b_{0}a^{-s}$.
Taylor expansion at $2$, termwise differentiation there and interchange of non-negative sums give
\[
D\paren{0}=\sum_{l\geq0}\frac{\paren{-2}^{l}}{l!}D^{\paren{l}}\paren{2}
=\sum_{n\geq1}\frac{b_{n}}{\paren{a+n}^{2}}\sum_{l\geq0}\frac{\paren{2\log\paren{a+n}}^{l}}{l!}
=\sum_{n\geq1}b_{n}.
\]
Since the non-zero coefficients are bounded away from zero, only finitely many can occur.
\end{proof}

\subsection{A characterisation of duplication}\label{sec:duplication}

For the remainder of this section every rule is of the form \textup{(U)} or \textup{(R)}.
We first show that if only unary primitives are duplicative, then only finitely many distinct heights can occur more than once.

\begin{lemma}\label{lem:endpoint}
Suppose that every rule is of the form \textup{(U)} or \textup{(R)} and that every rule of the form \textup{(R)} is non-duplicative.
If the $i$--th duplicative redex of a non-normalising term $t$ is $\D_{i}A_{i}$, then
\[
h_{i+1}^{\weight}\paren{t}-h_{i}^{\weight}\paren{t}\geq\Ord\paren{A_{i}}.
\]
\end{lemma}

\begin{proof}
Count the variable occurrences up to the right endpoint of each redex in the fully parenthesised term, including those of the redex itself.
At a leftmost-innermost step all the arguments are normal and there is no redex strictly to the left of the one contracted.
For a non-duplicative rule the contractum is either the sole argument or a right-associated product of all the arguments in order.
Thus the next redex, if any, ends at or after the end of the last argument, so the count cannot decrease.
For $\D_{i}A_{i}$ the contractum is a product of at least two copies of $A_{i}$.
Since $A_{i}$ is normal, the next redex ends at or after the end of the second copy.
The count therefore increases by at least $\Ord\paren{A_{i}}$ and cannot decrease in the intervening non-duplicative steps.
\end{proof}

\begin{proposition}\label{prop:dichotomy}
Suppose that every rule of the form \textup{(R)} is non-duplicative.
For any non-normalising term $t$, the sequence $h^{\weight}\paren{t}$ is either eventually constant or eventually strictly increasing.
In the latter case $\zeta_{t}^{\weight}\paren{s,a}$ converges absolutely for $\repart s>1$ and $Z_{t}^{\weight}\paren{s,a;q}$ differs from it by a finite sum.
\end{proposition}

\begin{proof}
As in \prettyref{prop:subsequence}, leftmost-innermost reduction eventually enters a non-normalising product $UV$ of two normal terms.
By \prettyref{lem:descent}, we thus reach a redex $\D A$ with $\D$ unary and duplicative, $A$ normal and $N\paren{\D A}=\bot$.
The surrounding context contributes a fixed shift to all subsequent heights.

By hypothesis $\weight=\Ord$ and every duplicative contraction is unary.
Put $d:=\Ord\paren{A}$.
If $d=0$, every reduct of $\D A$ is closed, so all subsequent heights equal the fixed shift.
Suppose that $d>0$.
We claim that
\[
\D A\tow^{\ast}\Lambda\sqbra{UV},\quad UV\notin\Nf_{\Basis} \quad\Longrightarrow\quad \Ord\paren{V}\geq d.
\]
This holds initially since $A$ is normal.
Suppose that $\X u_{1}\cdots u_{n}$ is contracted in a reduct of $\D A$.
By induction, $\Ord\paren{u_{n}}\geq d$.
In every application in $t_{\X}$ the right operand contains $x_{n}$ by \textup{(U)} or \textup{(R)}.
Hence each application introduced by the rule has a right operand containing $u_{n}$.
For an application properly containing the redex, the claim follows from non-erasure, since the application was already non-normal before the contraction.
All other applications are unchanged or copied from the arguments.
This proves the claim.

Thus every subsequent duplicative redex $\D_{i}A_{i}$ satisfies $\Ord\paren{A_{i}}\geq d$.
By \prettyref{lem:endpoint}, for $h:=h^{\weight}\paren{t}$ we have
\[
h_{i+1}-h_{i}\geq\Ord\paren{A_{i}}\geq d>0
\]
for all sufficiently large $i$.
In particular $m_{h}\paren{n}\in\set{0,1}$ and $\sqbra{m_{h}\paren{n}}_{q}=m_{h}\paren{n}$ for all sufficiently large $n$, proving both assertions concerning the series.
\end{proof}

A duplicative rule of the form \textup{(R)} suffices for the following construction, even if the penultimate argument occurs only once.

\begin{proposition}\label{prop:multiplicities}
Suppose that $\B,\M\in\Basis$ and that $\X$ has a duplicative rule of the form \textup{(R)} of arity $d$ with word $j_{1}\cdots j_{m}$.
Put
\[
k:=\#\set{a\mid 1\leq a\leq m,\ j_{a}=d-1},\qquad
C:=\X\underbrace{\M\cdots\M}_{d-2},\qquad
S_{n}:=\sum_{i=0}^{n-1}k^{i}.
\]
For a variable symbol $x$ let
\[
A_{0}:=\B x\paren{\B\M C},\qquad A_{n+1}:=C A_{n},\qquad t:=\M A_{0}.
\]
Then $t$ is non-normalising and $h^{\weight}\paren{t}$ is the concatenation of the blocks
\[
\paren{S_{n+1},\underbrace{S_{n+1}+k^{n},\ldots,S_{n+1}+k^{n}}_{n\ \text{terms}}}
\qquad\paren{n\in\Nat}.
\]
In particular the spectrum is locally finite and the multiplicities are unbounded.
\end{proposition}

\begin{proof}
Since $C A_{n}$ is a partial application of $\X$ to $d-1$ arguments, each $A_{n}$ is normal and
\[
\weight\paren{A_{0}}=1,\qquad \weight\paren{A_{n+1}}=k\weight\paren{A_{n}}=k^{n+1}.
\]
The $n$--th stage starts with $\M A_{n}\toli A_{n}A_{n}$.
For $j=n,\ldots,1$ put $u_{i}:=\M$ for $1\leq i<d-1$ and $u_{d-1}:=A_{j-1}$.
Since $j_{m}=d-1$, we have
\[
\begin{gathered}
A_{j}A_{n}=\X u_{1}\cdots u_{d-1}A_{n}\toli V_{1},\\
V_{m}:=A_{j-1}A_{n},\qquad V_{i}:=u_{j_{i}}V_{i+1}\quad\paren{1\leq i<m}.
\end{gathered}
\]
All the left operands are normal, so reduction proceeds in $A_{j-1}A_{n}$.
The $k-1$ copies of $A_{j-1}$ to its left contribute $\paren{k-1}k^{j-1}$ to the weight of the context.
Finally
\[
A_{0}A_{n}\toli x\paren{\paren{\B\M C}A_{n}}\toli x\paren{\M A_{n+1}},
\]
which starts the next stage.
Stage $n$ has $n+1$ duplicative contractions, one of $\M A_{n}$ and one of each $A_{j}A_{n}$ for $1\leq j\leq n$, followed by two non-duplicative $\B$--contractions in the reduction of $A_{0}A_{n}$.
This gives an infinite leftmost-innermost reduction.

Let $L_{n}$ be the weight of the left context at the start of stage $n$.
Then
\[
L_{0}=0,\qquad L_{n+1}-L_{n}=1+\sum_{j=1}^{n}\paren{k-1}k^{j-1}=k^{n},
\qquad L_{n}=S_{n}.
\]
The height of $\M A_{n}$ is $S_{n}+k^{n}=S_{n+1}$.
For $1\leq j\leq n$ the height of $A_{j}A_{n}$ is
\[
S_{n}+\sum_{i=j+1}^{n}\paren{k-1}k^{i-1}+\weight\paren{A_{j}A_{n}}
=S_{n}+\paren{k^{n}-k^{j}}+k^{j}+k^{n}=S_{n+1}+k^{n}.
\]
This proves the block formula.
Since $S_{n+1}\geq n+1$, each height occurs only finitely often, whereas $S_{n+1}+k^{n}$ occurs at least $n$ times.
\end{proof}

\begin{samepage}

\begin{theorem}\label{thm:duplication}
Suppose that $\B,\M\in\Basis$ and every rule is of the form \textup{(U)} or \textup{(R)}.
Fix $0<q_{1}<q_{2}<1$.
The following conditions are equivalent.

\begin{enumerate}
\item Every rule of the form \textup{(R)} is non-duplicative.
\item The ordinary trace $\Tr$ is invariant under weak equivalence, or equivalently, $\At$ is a $\Basis$--algebra.
\item For every non-normalising term $t$, only finitely many heights in $h^{\weight}\paren{t}$ have multiplicity at least two.
\item For every non-normalising term $t$, the function $\qcoeff Z_{t}^{\weight}\paren{s,1;q}$ extends to an entire function of $s$.
\item For every non-normalising term $t$, the difference
\[
Z_{t}^{\weight}\paren{s,1;q_{2}}-Z_{t}^{\weight}\paren{s,1;q_{1}}
\]
extends to an entire function of $s$.
\end{enumerate}

\end{theorem}

\end{samepage}

\begin{proof}
For rules of the form \textup{(U)} or \textup{(R)}, condition \eqref{eq:p} holds precisely when \textup{(1)} holds.
Since $\M\M$ is non-normalising, \prettyref{thm:trace} and \prettyref{cor:trfpc} give the equivalence of \textup{(1)} and \textup{(2)}.

By \prettyref{prop:dichotomy}, \textup{(1)} implies \textup{(3)}, even when one height occurs infinitely often.
If \textup{(1)} fails, the locally finite spectrum of \prettyref{prop:multiplicities} has unbounded multiplicities, contradicting \textup{(3)}.
Finally, \prettyref{prop:coeff} gives the equivalence of \textup{(3)}, \textup{(4)} and \textup{(5)}.
\end{proof}

By \prettyref{prop:coeff}, we may use any fixed $a>0$ in place of $1$ in \textup{(4)} and \textup{(5)}.
In \textup{(4)} we may also replace $\qcoeff$ by $\coeff{j}$ for any fixed $j\geq1$.
Indeed, under \textup{(1)} all these coefficients are finite Dirichlet sums, whereas the term in \prettyref{prop:multiplicities} has infinitely many heights of multiplicity greater than $j$ for every $j$.

\subsection{Abscissae of convergence and poles}

\begin{example}\label{exa:statman}
Consider the two $\BMI$--terms studied in \citep[Section~4]{Imamura_2026a}.
For $F_{x}=\M\paren{\B x\M}$ the successive heights are $1,2,\ldots$.
Hence
\[
\zeta_{F_{x}}\paren{s,a}=\Hurwitz\paren{s,a+1}.
\]
In \prettyref{exa:finite}, the term $\D A$ has exactly the same spectral zeta function, although the labels of the first contractions differ.

To compute the heights of $Tx$, put
\[
T:=\B\M\paren{\B\paren{\B\M}\B},\qquad
V_{0}:=\B\M\paren{\B x},\qquad V_{n+1}:=\B xV_{n}.
\]
All $V_{n}$ are normal.
For every normal $V$, induction on $n$ gives
\[
V_{n}V\toli^{\ast}x^{n}\paren{\M\paren{\B xV}}
\]
by contractions of $\B$ alone.
Hence
\[
Tx\toli^{\ast}\M V_{0},\qquad
\M V_{n}\toli V_{n}V_{n}\toli^{\ast}x^{n}\paren{\M V_{n+1}}.
\]
At the contraction of $\M V_{n}$, the preceding stages contribute $\sum_{j<n}j$ occurrences of $x$ to the left of the redex, so
\[
h_{n}\paren{Tx}=\sum_{j<n}j+\Ord\paren{V_{n}} =\frac{n\paren{n-1}}{2}+n+1=1+\frac{n\paren{n+1}}{2}.
\]
Hence
\[
\zeta_{Tx}\paren{s,a}= \sum_{n=0}^{\infty}\paren{a+1+\frac{n\paren{n+1}}2}^{-s}.
\]
In particular, its abscissa of convergence is $1/2$.
For a non-empty compact subset $K$ of $\repart s>0$ put $\delta=\min_{s\in K}\repart s$.
Uniformly on $K$ we have
\[
\paren{a+1+\frac{n\paren{n+1}}2}^{-s}-2^{s} n^{-2s} =O_{K,a}\paren{n^{-2\delta-1}}\qquad\paren{n\to\infty}.
\]
Thus $\zeta_{Tx}\paren{s,a}-2^{s}\Hurwitz\paren{2s,1}$ extends holomorphically to $\repart s>0$.
It follows that $\zeta_{Tx}\paren{s,a}$ extends meromorphically to this half-plane with a simple pole at $s=1/2$ of residue $1/\sqrt{2}$.
By \prettyref{cor:analytic}, $Tx\neqw F_{x}$.
\end{example}

\begin{example}\label{exa:alternating}
Adjoin to $\B$ and $\M$ the numeral $\Church{k}fz\tow f^{k}z$ for $k\geq2$.
Put
\[
A_{0}:=\B\M\paren{\Church{k}\paren{\B x}},\qquad A_{n+1}:=\paren{\B x}^{k} A_{n},\qquad U:=\M A_{0}.
\]
For every normal term $V$, induction on $n$ gives
\[
A_{n}V\toli^{\ast} x^{kn}\paren{\M\paren{\Church{k}\paren{\B x}V}},
\]
where only $\B$ is contracted.
Thus
\[
\M A_{n}\toli A_{n} A_{n} \toli^{\ast} x^{kn}\paren{\M\paren{\Church{k}\paren{\B x}A_{n}}} \toli x^{kn}\paren{\M A_{n+1}}.
\]
In $\tau^{\wchar}\paren{U}$ we therefore have $\X_{2n}=\M$ and $\X_{2n+1}=\Church{k}$ for every $n\in\Nat$.

Since $\weight\paren{\Church{k}\paren{\B x}}=k$, we have $\weight\paren{A_{n}}=k\paren{n+1}$.
The preceding stages contribute $k\sum_{j<n}j$ to the height of $\M A_{n}$, so
\[
h_{2n}^{\weight}\paren{U}=k\sum_{j<n}j+\weight\paren{A_{n}} =k\paren{1+\frac{n\paren{n+1}}{2}}.
\]
Moreover,
\[
\weight\paren{\Church{k}\paren{\B x}A_{n}} =k+\weight\paren{A_{n}}=\weight\paren{A_{n+1}},
\]
so $h_{2n+1}^{\weight}\paren{U}=h_{2n+2}^{\weight}\paren{U}$.
Each height except the first occurs twice, once for each primitive.
In terms of $T$ in \prettyref{exa:statman}, we obtain
\[
\zeta_{U}^{\weight}\paren{s,a}=2k^{-s}\zeta_{Tx}\paren{s,a/k}-\paren{a+k}^{-s}, \qquad \res_{s=1/2}\zeta_{U}^{\weight}\paren{s,a}=\sqrt{\frac2k}.
\]
By \eqref{eq:coeff},
\[
\qcoeff Z_{U}^{\weight}\paren{s,a;q}=k^{-s}\zeta_{Tx}\paren{s,a/k}-\paren{a+k}^{-s},
\qquad \coeff{j}Z_{U}^{\weight}\paren{s,a;q}=0\quad\paren{j\geq2}.
\]
For $k=4$ the ordinary functions of $U$ and $Tx$ have the same principal part at their only pole in $\repart s>0$, since both residues are $1/\sqrt{2}$.
Yet $\qcoeff Z_{U}^{\weight}$ has a pole at $s=1/2$, whereas $\qcoeff Z_{Tx}^{\weight}=0$.
Thus $U\neqw Tx$ by the invariance of principal parts for each coefficient.
\end{example}

We now compute the ordinary and regularised spectral zeta functions of the term $t$ in \prettyref{prop:multiplicities}.

\begin{example}\label{exa:linear}
Suppose that $k=1$, as for the rule $\X fgz\tow f\paren{f\paren{gz}}$.
For $n\geq1$ the last $n$ entries of block $n$ coincide with the first entry of block $n+1$.
Thus, for $h:=h^{\weight}\paren{t}$,
\[
m_{h}\paren{0}=0,\qquad m_{h}\paren{1}=1,\qquad m_{h}\paren{l}=l-1\quad\paren{l\geq2}.
\]
For $a>0$ we obtain
\begin{align*}
\zeta_{t}^{\weight}\paren{s,a}
&=\paren{a+1}^{-s}+\Hurwitz\paren{s-1,a+2}-\paren{a+1}\Hurwitz\paren{s,a+2},\\
Z_{t}^{\weight}\paren{s,a;q}
&=\paren{a+1}^{-s}+\frac{1}{1-q}\paren{\Hurwitz\paren{s,a+2}-\sum_{l\geq2}\frac{q^{l-1}}{\paren{a+l}^{s}}}.
\end{align*}
Since $l-1\sim l$ and $\sqbra{l-1}_{q}\to1/\paren{1-q}$, the abscissae of absolute convergence are $2$ and $1$, respectively.
The series with coefficients $q^{l-1}$ converges locally uniformly on $\Complex$.
Hence the ordinary function has simple poles at $2$ and $1$, and the regularised function has only a simple pole at $1$.
In fact
\[
\coeff{j}Z_{t}^{\weight}\paren{s,a;q}=\Hurwitz\paren{s,a+j+2}\qquad\paren{j\geq1}.
\]
\end{example}

\begin{example}\label{exa:unbounded}
Suppose that $k\geq2$, as for $\X=\Church{k}$.
The blocks have disjoint sets of heights.
For $a=1/\paren{k-1}$ we have
\[
a+S_{n+1}=\frac{k^{n+1}}{k-1},\qquad
a+S_{n+1}+k^{n}=\frac{\paren{2k-1}k^{n}}{k-1}.
\]
Put $u:=k^{-s}$.
Summing over the blocks gives, for $\repart s>0$,
\begin{align*}
\zeta_{t}^{\weight}\paren{s,a}&=\paren{k-1}^{s}\paren{\frac{u}{1-u}+\paren{2k-1}^{-s}\frac{u}{\paren{1-u}^{2}}},\\
Z_{t}^{\weight}\paren{s,a;q}&=\paren{k-1}^{s}\paren{\frac{u}{1-u}+\paren{2k-1}^{-s}\frac{u}{\paren{1-u}\paren{1-qu}}},\\
\coeff{j}Z_{t}^{\weight}\paren{s,a;q}&=\paren{\frac{k-1}{2k-1}}^{s}\frac{u^{j+1}}{1-u}\qquad\paren{j\geq1}.
\end{align*}
The terms of multiplicity one already preclude convergence at $s=0$, so both series have abscissa of absolute convergence $0$ for every $a>0$.

For $a=1/\paren{k-1}$ these formulae give meromorphic continuations to the whole plane.
The ordinary function has double poles at $s=2\pi i l/\log k$ for $l\in\Integers$ and no other poles.
For $0<q<1$ the poles of the regularised function are simple and occur at
\[
s=\frac{2\pi i l}{\log k},\qquad s=\frac{\log q+2\pi i l}{\log k}\qquad\paren{l\in\Integers}.
\]
Indeed, at $u=1$ we have $\abs{\paren{2k-1}^{-s}/\paren{1-q}}=\paren{1-q}^{-1}>1$, so the two residues cannot cancel.
At $qu=1$ only the second summand has a pole.
The two poles corresponding to each $l$ coalesce as $q\uparrow1$.
\end{example}

By \prettyref{exa:statman} and \prettyref{exa:unbounded}, the abscissae $1,1/2$ and $0$ all occur for the same basis $\set{\B,\M,\two}$.
Adding the primitive of \prettyref{exa:linear} gives a basis for which $2$ also occurs.

\begin{problem}\label{prob:abscissa}
For a fixed basis $\Basis$ consisting of primitives of the form \textup{(U)} or \textup{(R)}, which values in $\sqbra{0,+\infty}$ occur as the abscissa of absolute convergence of $\zeta_{t}^{\weight}\paren{s,a}$ for non-normalising $\Basis$--terms $t$ with locally finite spectrum?
Here $+\infty$ means that the half-plane of absolute convergence is empty.
\end{problem}

\section*{AI Disclosure}

Generative AI tools were substantively used during the research.
OpenAI ChatGPT (GPT-6.3 Astra) was used for research discussions and proof development.
OpenAI Codex (GPT-6.2 Astra) and Google Gemini 4 Neon were used for typesetting and proofreading the manuscript.
DeepL was used for language editing.

The author proposed a generalisation of trace invariant that tracks all variable symbols and all duplicative contractions simultaneously, along with the associated spectral zeta functions.
The author guided the research direction, verified all mathematical content, and refined the definitions, proofs and explanations.

The author takes full responsibility for the content of the paper.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}